\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dd}{\mathrm d}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\hypersetup{pdftitle={Critical constants for the central limit theorem under maximal correlation mixing},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. Critical constants for the central limit theorem under maximal correlation mixing},pdfkeywords={maximal correlation, central limit theorem, Hilbert inequality, semidefinite programming}}
\title{Critical constants for the central limit theorem under maximal correlation mixing}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In central limit theorems that combine maximal correlation mixing with a moment condition, a constant multiplying the prescribed rate may decide whether the conclusion holds. We study this constant in the nonsummable regime of Ibragimov's dyadic criterion. For a decreasing rate $h\to0$ write $H(x)=\int_1^x h(\lfloor t\rfloor)\,dt/t\to\infty$ and $R=\liminf\log L(x)/H(x^2)$. Among centered strictly stationary sequences with diverging partial-sum variance and finite $\mathbb E X_0^2 L(|X_0|)$, the infimum of the multipliers $d$ permitting failure under $\rho\le dh$ lies between $\pi R/4$ and $\pi R/3$. Both bounds apply even if failure excludes every nondegenerate affine limit. We express the infimum for the standard central limit theorem by a sequence of finite semidefinite programs. The coefficient of their logarithmic growth is exactly $2/\pi$ when $dH$ tends to zero. A smoothed variance identity and a bounded filter relate the constants to Hilbert's inequality.
\end{abstract}


\section{Introduction}
Fix a moment condition and a rate of decay of maximal correlation. How large can the multiplier of that rate be before the central limit theorem can fail? For a sequence $X$ let $\rho(k)$ be the supremum of absolute correlations of nonconstant square-integrable tests measured through time zero and from time $k$ onwards, respectively. Write $S_n=\sum_{i=1}^n X_i$.

Extend $h$ to the positive real line by $h(t)=h(\max(1,\lfloor t\rfloor))$. Put
\[
 H(x)=\int_1^x h(t)\,\frac{dt}{t},\qquad
 R=\liminf_{x\to\infty}\frac{\log L(x)}{H(x^2)}.
\]
Here $h$ decreases to zero, $H(\infty)=\infty$, and $L\ge1$ is nondecreasing and finite. Consider a strictly stationary centered real sequence with $\rho(k)\le d h(k)$, $\sigma_n^2=\E S_n^2\to\infty$, and $\E X_0^2 L(|X_0|)<\infty$.

Let $d_*$ be the infimum of the $d>0$ for which some such process fails to satisfy $S_n/\sigma_n\Rightarrow N(0,1)$. Define $d_{\rm aff}$ by requiring that no deterministic affine normalization have a nonconstant full weak limit. The infimum of an empty set is infinity. We allow $R=0$ and $R=\infty$. In the former case the bounds below give both infima zero, even though at multiplier zero the variables are independent. In the latter case every finite multiplier gives the central limit theorem.

\begin{theorem}[Bounds at a fixed rate]\label{critical}
\[
                    \frac{\pi}{4}R\le d_*\le d_{\rm aff}\le\frac{\pi}{3}R .
\]
The same bounds hold for reversible sequences. In fact imposing time reversal leaves both sets of failure multipliers unchanged.
\end{theorem}

For example, $h(k)=1/\log(e+k)$ and $L(x)=(\log(e+x))^u$ give $R=u$. The distinction between the two infima matters. A sequence of sums can lose variance in a weak limit and still admit a Gaussian limit under a smaller normalization.

\subsection{A finite optimization}
The remaining uncertainty for $d_*$ concerns the amplification of a rare observation inside a finite block. Write $\Gamma_d(N)$ for the largest integrated square of the sum of a nonnegative word of length $N$, given unit integrated sum of squares and the cut constraints (C) of Section~\ref{finite}. The alphabet is finite. All functions of the two fragments enter the constraints.

\begin{theorem}[Scalar infimum and small multipliers]\label{program}
\[
 d_*=\inf\left\{d>0:\ \liminf_{x\to\infty}
 \frac{\log L(x)-\log\Gamma_d(\lfloor x^2\rfloor)}{H(x^2)}
 <\frac{2d}{\pi}\right\}.
\]
As $N\to\infty$ with $d=d_N>0$ and $dH(N)\to0$, one has
$\log\Gamma_d(N)\sim (2/\pi)dH(N)$.
\end{theorem}

This is a formula for an infimum. It does not decide attainment or express $d_{\rm aff}$ by the same programs. For fixed positive $d$, $dH(N)$ diverges, so the asymptotic formula with varying $d$ cannot be substituted into the infimum.

\subsection{Where the constants enter}
Ibragimov \cite{ib} obtained the central limit theorem under summability of the dyadic maximal correlations. Peligrad \cite{pe87} gave a sufficient condition balancing this sum against additional integrability. Bradley's examples \cite{br80,br87} and the sufficient conditions in Matsui \cite[Corollary~2.3]{mat} illustrate the role of the multiplier for logarithmic rates. In the discussion after that corollary Matsui asks which smaller logarithmic moments admit counterexamples. For $h(k)=1/\log(e+k)$ the bounds above give failure examples for every $d>\pi u/3$ and a guarantee for $d<\pi u/4$, in natural logarithms. They leave a gap between these two ranges.

For an exact comparison, Matsui takes logarithms to base two. His Corollary~2.3(a) assumes $\rho(n)\le\alpha/\log_2 n$ for large $n$ and logarithmic moment exponent $2\alpha$. The rate coefficient in natural logarithms is therefore $\alpha\log 2$. In our example that result gives the guarantee up to $d=u(\log 2)/2$. Our lower estimate gives a larger open interval. In defining our infima we use inequalities at all lags, while the lower estimate itself only uses the eventual bound. Matsui's Remark~2.4(ii) explains the dependence on the constants of Bradley's construction.

The question here concerns the multiplier even for $h$ with abrupt drops. The qualitative comparison with $\sum_{j\le\log_2 x}h(2^j)$ in \cite{okechukwu-moments} follows also from Theorem~\ref{critical}, since the integral of a monotone rate over a doubling is between its two endpoint values times $\log 2$.

One needs to control both the possible decrease in the variance of the old observations and the increase in the variance contributed by the tail. The two bounds in (H4) below have logarithmic coefficient $2d/\pi$ apiece. They add to $4d/\pi$, giving the sufficient side. For the examples we realize decay arbitrarily close to $2d/\pi$ and amplification close to $d/\pi$. Replacing the second estimate by its optimal finite value gives the infimum formula. The common $\pi$ comes from Hilbert's integral kernel \cite[Theorems~315--317]{hilbert}. In their spectral characterization, Deligiannidis and Utev \cite[Theorem~1.1]{du} relate regular variation of the sum variance to that of spectral mass near zero. We need the size of the slowly varying factor in terms of the prescribed correlations, uniformly even over functions of one observation. This is the purpose of (H1)--(H4).

\section{The logarithmic Hilbert bound}\label{variance}

Smooth the variance per observation so that its logarithmic derivative is the covariance of two tests facing each other across a gap. An almost extremal test is $t^{-1/2}$ on a long multiplicative interval. This replaces a succession of single doubling bounds with an average over all dilations.

\subsection{Two comparison scales}
Let $Y_i$ be a centered square-integrable function of $X_i$. Introduce an independent uniform $U$ on $[0,1]$ and set $Y(t)=Y_{\lfloor t+U\rfloor}$. Write
\[
 V_Y(s)=\E\left(\int_0^s Y(t)\,dt\right)^2,\qquad D(s)>0 .
\]
We use either of two conventions for $D$ at large arguments:
\[
 \text{(i)}\quad Y=X,\quad D(s)=V_X(s),
 \qquad
 \text{(ii)}\quad \|Y_0\|_2\le1,\quad
 D(s)=\max\{s,\sup_Y V_Y(s)\}.
\]
In both conventions $D(s)\to\infty$. Indeed the continuous integral differs from the ordinary sum at $\lfloor s\rfloor$ by at most three one-site norms in $L^2$. Below every $o(D(s))$ is uniform in $Y$ under (ii). The common phase makes the interpolation stationary under real translations. We only apply mixing at a fixed phase, to tests whose conditional means vanish. A test that could recover the common phase on both sides would preclude applying such a bound to the interpolated process as a whole.

For every $M<\infty$,
\[
 \sup_{0\le u\le M}|V_Y(su)-uV_Y(s)|=o(D(s)). \tag{H1}
\]
Here is a direct proof. For $0\le v\le s$, use two blocks of lengths $v$ and $s-v$, shifting the second by a fixed gap $K$ such that $\rho(K-1)<1/2$. The cost in sum norm is at most $2K\|Y_0\|_2$. Conditional on the phase $U$ both sums have mean zero, and Cauchy--Schwarz in that phase gives the same correlation bound for their covariance. This bounds the squared norm of any prefix by $2(\sqrt{V_Y(s)}+2K\|Y_0\|_2)^2$. Joining a bounded number of such pieces bounds every $V_Y(v)$ up to $Ms$ by $O_M(D(s))$.

Now for fixed $m$ split into $m$ intervals of length $s/m$ and shift them apart by successive multiples of a fixed $K$. The change of the sum norm is $O_m(K\|Y_0\|_2)$ and the covariance errors are $O_m(\rho(K-1)D(s))$. First let $s$, then $K$, tend to infinity. This proves $m V_Y(s/m)= V_Y(s)+o(D(s))$. The same argument for a fixed number of those intervals proves (H1) on rational grids. Every leftover interval of length at most $s/m$ has norm at most $O(\sqrt{D(s)/m})+o(\sqrt{D(s)})$ by the prefix bound. Increasing $m$ proves (H1).

\subsection{A derivative across a cut}
Take a nonnegative smooth, nonzero $\psi$ supported in $[1,M]$. Define
\[
 I=\int_0^\infty(\psi*\psi)(z)\frac{dz}{z},\qquad
 f(y)=I^{-1}\int_y^\infty(\psi*\psi)(z)\frac{dz}{z}.
\]
Let $c_Y(t)=\E Y(0)Y(t)$. Since $V_Y''=2c_Y$ by stationarity and the continuity of the linearly interpolated covariance,
\[
 W_Y(s)=2\int_0^\infty c_Y(t) f(t/s)\,dt
 =s^{-1}\int V_Y(sz) f''(z)\,dz
 =V_Y(s)/s+o(D(s)/s).
 \tag{H2}
\]
Here $\int_0^\infty z f''(z)\,dz=1$. Now form $Z_\pm=s^{-1/2}\int_0^\infty \psi(t/s)Y(\pm t)\,dt$. Direct differentiation gives the exact identity (the convolution comes from $t+u$, the distance between $-t$ and $u$)
\[
 \boxed{\quad s W'_Y(s)=\frac2I \E Z_-Z_+ .\quad} \tag{H3}
\]
Indeed $-z f'(z)=(\psi*\psi)(z)/I$ and $\E Z_-Z_+=\int_0^\infty c_Y(sz)(\psi*\psi)(z)\,dz$ by the change of variables $z=(t+u)/s$. All differentiations have compactly supported kernels locally in $s$.
By (H1), $\E Z_\pm^2=\|\psi\|_2^2 V_Y(s)/s+o(D(s)/s)$. Indeed integrate by parts against the primitive of $Y(\pm t)$ and use its covariance
$[V_Y(t)+V_Y(u)-V_Y(|t-u|)]/2$. After rescaling the main kernel is $\min(t,u)$, whose double integral against $\psi'(t)\psi'(u)$ is $\int\psi^2$. Conditional on $U$ the tests are centered on supports separated by at least $\lfloor s\rfloor$ for large $s$. Applying the correlation bound and averaging as above gives
\[
 |s W'_Y(s)|\le
 \big(2\|\psi\|_2^2/I+o(1)\big)d h(s)D(s)/s.
\]
In (i) use $W_X(s)\sim D(s)/s>0$ and integrate the lower differential inequality. In (ii) put $Q(s)=\max(1,\sup_Y W_Y(s))$. By (H2), $Q(s)\sim D(s)/s$. Integration from a fixed sufficiently large $s_0$ gives
$Q(s)\le Q(s_0)+a d\int_{s_0}^s Q(t) h(t)\,dt/t$
for every $a>2\|\psi\|_2^2/I$. The supremum is measurable since each function is continuous, and locally bounded by the common derivative bound or by (H2). Comparing the right side with its derivative yields $Q(s)\le Q(s_0)\exp(a d H(s))$.

The ratio $I/\|\psi\|_2^2$ is the quadratic quotient of the kernel $1/(x+y)$, since $I=\int\!\int\psi(x)\psi(y)/(x+y)\,dx\,dy$. Take $\psi(t)=t^{-1/2}\mathbf1_{[1,M]}(t)$ by smooth approximation on that interval. With $m=\log M$, the logarithmic change of variables gives
\[
 \frac I{\|\psi\|_2^2}
 =\int_{-m}^m\left(1-\frac{|u|}{m}\right)\frac{du}{2\cosh(u/2)}
 \longrightarrow\pi.
\]
Converting back to integer sums proves, for every $a>2/\pi$ and all large $n$,
\[
 \sigma_n^2\ge c n\exp(-a d H(n)),\qquad
 \|S_n(Y)\|_2^2\le C n\exp(a d H(n))\|Y_0\|_2^2 .
 \tag{H4}
\]

\subsection{Truncating almost at the square root}
Assume $d<\pi R/4$. Choose $a>2/\pi$, $0<\beta<1/2$ and $r<R$ with $2\beta r>2ad$. This is possible by the strict hypothesis. Since $H(n^{2\beta})\ge2\beta H(n)$, truncating each $X_i$ at absolute value $n^\beta$ and centering gives sums $T_l$ with
\[
 \sup_{l_0\le l\le n}\frac{\|S_l-T_l\|_2^2}{\sigma_l^2}
 \le C e^{2adH(n)}\E[X_0^2\mathbf1_{\{|X_0|>n^\beta\}}]=o(1)
\]
for sufficiently large fixed $l_0$. The truncated centered fourth moment is $O(n^{2\beta})$. Compare Shao's maximal moment inequality \cite{shao}. We use a direct estimate to keep $2+\epsilon$ as the multiplier of the fourth moment of a half block. Here $H(n^{2\beta})\ge2\beta H(n)$ follows by concavity of $v\mapsto H(e^v)$. The estimate on the discarded variance uses $L(n^\beta)\ge\exp(rH(n^{2\beta}))$ and therefore needs no comparison between $L$ on opposite sides of a jump. For each $\epsilon>0$ the following recursion holds, for $b=\lfloor l/2\rfloor$,
\[
 \E T_l^4\le(2+\epsilon)\E T_b^4 + C_\epsilon\sigma_b^4+C_\epsilon n^{2\beta}.
\]
For clarity, separate the two length-$b$ blocks by a fixed gap $k$, allowing the second block to extend past $l$. If $P$ is conditional expectation to the opposite side minus the mean, then
\[
 \PP(|PZ|>t)\le4\rho(k)^2t^{-2}\E[Z^2\1_{\{|Z|>t/4\}}],
 \qquad \|PZ\|_4\le 128^{1/4}\sqrt{\rho(k)}\|Z\|_4 .
\]
The small part of $Z$ contributes at most $t/2$ pointwise. Integrate the tail bound against $4t^3\,dt$ for the second inequality. In the fourth power of the sum, the cubic-linear terms therefore cost $O(\sqrt{\rho(k)})\E T_b^4$ and the product of the squares costs at most $(\E T_b^2)^2+\rho(k)\E T_b^4$. We have $\|T_b\|_2\le 2\sigma_b$ above the fixed cutoff.

Restore at most $2k$ changed terms by $|u+v|^4\le(1+\delta)|u|^4+C_\delta |v|^4$ and choose $\delta$ small and $k$ large. Iterating without dividing by the changing variance, and using $\sigma_{\lfloor l/2\rfloor}^4/\sigma_l^4\to1/4$, the variance terms sum to $O(\sigma_n^4)$. The gap terms and terminal term sum to $O(n^{2\beta+\log_2(2+\epsilon)})=o(\sigma_n^4)$ on choosing $\epsilon$ small since $H(n)=o(\log n)$. Thus the squared standardized sums are uniformly integrable.

This is the criterion of Denker \cite{den}. Indeed, separate a fixed number $m$ of equal blocks by growing gaps of length $o(\sigma_{\lfloor n/m\rfloor})$. Their characteristic functions factor up to $o(1)$, and the variance ratio tends to $1/m$ by (H1). Uniform integrability gives the quadratic expansion $1-t^2/(2m)+o_m(1/m)$ uniformly for the characteristic function of a standardized block at $t/\sqrt m$. Letting $n$ and then $m$ tend to infinity proves the claim. \hfill\(\square\)

\section{A bounded channel removing long-run variance}

We next give an upper estimate for \emph{every} nondecreasing finite $L\ge1$. We use a bounded finite-memory input followed by two filters. The first can act arbitrarily slowly. The second, applied to independent noise, gives the exact exponent $2/\pi$ from (H4) for variance decay. The fact that the first filter has finite length separates their mixing costs.

\begin{lemma}[Bounded filter]\label{filter}
Suppose $0<\pi a<d$, $\rho_Y(k)\le d_0 h(k)$ for some $d_0<d$, and $Y$ is a bounded centered stationary process of the form
$Y_i=f(U_{i-m},\ldots,U_i)$ for i.i.d. site variables. Fix arbitrary tolerances $\tau_1,\tau_2>0$ for one-site $L^2$ distance and essential supremum. There is a centered stationary $X$ satisfying
\[
 \rho_X(k)\le d h(k),\quad
 \|X_0-Y_0\|_2\le\tau_1,\quad
 \|X_0\|_\infty\le 4\|Y_0\|_\infty+\tau_2,
\]
and with constants depending on this construction
\[
 c n e^{-2aH(n)}\le \Var S_n(X)\le C n e^{-2aH(n)}
 \quad(n\text{ large}). \tag{F}
\]
\end{lemma}

For any fixed observation length $n_0$, the inequality $\|S_{n_0}(X)-S_{n_0}(Y)\|_2\le n_0\tau_1$ lets us preserve the fluctuations of the input to arbitrary accuracy. Its long-run variance must nevertheless decay at the prescribed rate. We first smooth a bounded input to control arbitrary functions of it, then estimate the matrix by which the tail of the noise affects later observations.

\subsection{Smoothing only what is necessary}

First replace $Y$ by $Z$, making the one-site $L^2$ change arbitrarily small. At each site independently, with small probability sample a uniform variable on $[-B,B]$, and otherwise add small independent centered uniform noise to $Y_i$. Here $B$ is just above $\|Y_0\|_\infty$ and the latter noise is small enough to stay inside $[-B,B]$. The result is centered with finite memory and $\rho_Z\le\rho_Y$ by adjoining independent site variables. Given the original i.i.d. inputs, the output variables are independent, with densities relative to this common uniform law between fixed positive constants $b,B'$.

Uniformly in $k$, the conditional law of the past $Z_{i<k}$ given $Z_{i\ge k}$ satisfies a Poincar\'e inequality
\[
 \Var(F\mid Z_{i\ge k})\le C_Z\E[\|\nabla F\|_2^2\mid Z_{i\ge k}] \tag{F1}
\]
for smooth functions of finitely many past coordinates, with arbitrary parameters fixed by the future.

\lead{The unconditional inequality} First keep the site inputs fixed. A single interval with such a density has a uniform finite Poincar\'e constant by writing a function difference as an integral of its derivative and using Cauchy--Schwarz. The product inequality follows by successive conditioning. This bounds the mean of the variance given the i.i.d. inputs.

For the variance of the conditional mean, use the resampling inequality of Efron and Stein \cite{efron} in Steele's nonsymmetric form \cite{stein}. Resample each i.i.d. input separately and sum the expected squared changes. This is an upper bound by revealing inputs in order and applying conditional Jensen to each forecast increment. For each input index, the corresponding difference of successive forecasts is the conditional mean of the resampling difference, with later inputs and the replacement integrated out. Orthogonality of the increments gives the bound. A change affects at most $m+1$ output densities. Fix the unaffected outputs and let $P,P'$ be the two product laws on the affected coordinates. Writing $w=\dd P'/\dd P$ gives
\[
 |\E_{P'}F-\E_P F|^2
 =|\E_P[(w-1)(F-\E_P F)]|^2
 \le ((B'/b)^{m+1}-1)\Var_P F,
\]
since $0\le w\le (B'/b)^{m+1}$ and $\E_P w=1$. Apply the product inequality to these coordinates, then average over the unaffected outputs using Jensen's inequality. Each output coordinate is charged at most $m+1$ times. This proves the unconditional bound.

\lead{Conditioning at the cut} Given finitely many future observations, the conditional density of the old inputs through $k-1$ relative to their product law is bounded above and below by positive constants independent of the number of observations. Indeed only the first $m$ observation densities can involve old inputs. To see the uniformity, fix the observed values. In the product of their densities, bound the first $m$ factors between $b^m$ and $(B')^m$, adding factors one if necessary. The integral of the remaining product over the later inputs is independent of the old inputs. It cancels when we divide by the marginal density of the observations. Thus the density ratio lies between $D^{-1}$ and $D$ with $D=(B'/b)^m$. The past outputs inherit this comparison because their extra sampling variables are independent of the future given the old inputs.

If $C_0$ is the unconditional constant, bounding the conditional variance by the squared error from the unconditional mean costs a factor $D$ and returning the gradient integral to the conditional law costs another $D$. This proves (F1) with $C_Z=D^2 C_0$ for any finite future. Martingale convergence gives the claim for the full future, first for fixed tests, then for tests with future parameters by simple approximation in the function and its derivatives.

\lead{The independent noise} Independently of the input, take bounded centered i.i.d. innovations $e_i$ with density $f$ having finite location Fisher information $I_e=\int (f')^2/f$ and Poincar\'e constant $C_e$ with $I_e C_e$ arbitrarily close to one. The variance bound is the one-dimensional Brascamp--Lieb inequality \cite{blas}. Here is an explicit choice and proof. On $(-M,M)$ take
$f(t)$ proportional to $\exp(-t^2/2)(1-t^2/M^2)^4$ and zero elsewhere. Direct expansion of the squared score and dominated convergence give $I_e\to1$. For $V=-\log f$, $V''\ge1$. For a smooth centered $g$ define $v(t)=f(t)^{-1}\int_{-M}^t gf$. Integration by parts gives
\[
 \int g^2 f=-\int g'v f,\qquad
 \int g^2 f=\int (v')^2f+\int V''v^2f .
\]
To see the asserted convergence of the information, write the score as $t+8t/(M^2-t^2)$. Its square times $(1-t^2/M^2)^4$ is bounded by $C(1+t^2)$ for $M\ge1$. The boundary terms vanish as $v$ vanishes linearly at the endpoints. Cauchy--Schwarz proves $C_e\le1$.

\subsection{The cost of whitening}

Take a large starting index $N$. Define a probability distribution $J$ on the positive integers with tail $T(0)=1$ by
\[
 J_g=T(g-1)-T(g)=\mathbf1_{\{g\ge N\}}\,a h(g)T(g-1)/g .
\]
It has $T(n)\asymp_N e^{-aH(n)}$ by taking logarithms and comparing sums and integrals. Let $R_0=1$, $R_i=\sum_{u=1}^i J_u R_{i-u}$ for $i>0$, the coefficients of the formal inverse of $I-J$. For $i\ge0$, $v\ge1$ put
\[
 D(i,v)=\sum_{u=0}^i R_u J_{i+v-u}.
\]
For every fixed $0<\gamma<1/2$,
\[
 D(i,v)\le (1+o_N(1))\,a h(\max(v,N))
 \,(i+v)^{\gamma-1} v^{-\gamma}. \tag{F2}
\]
Indeed $D(i,v)=J_{i+v}+\sum_{u=1}^i J_u D(i-u,v)$. The key estimate, uniform in $i,v$, is
\[
 \sum_{u=1}^i J_u\left[(1-u/(i+v))^{\gamma-1}-1\right]
 \le C_\gamma a h(N)T(i).
\]
For $i<N$ this is empty. For $N\le u\le i$, $T(u-1)/T(i)\le C(i/u)^{1/2}$ by the product formula for large $N$. Below $i/2$ use the bound $C u/i$ on the bracket and sum. Above $i/2$ use $((i+1)/(i+1-u))^{1-\gamma}$, whose sum is $O_\gamma(i)$. Thus the weighted recursion on the proposed right side leaves a fraction at least $(1-C_\gamma a h(N))T(i)$ for the inhomogeneous term. This covers $J_{i+v}$ with an overall factor $(1-C_\gamma a h(N))^{-1}$, proving (F2) by induction. To make this last comparison explicit, set $K(i,v)=a h(\max(v,N))(i+v)^{\gamma-1}v^{-\gamma}$. Then
\[
 \frac{J_{i+v}}{K(i,v)}\le T(i)\Big(\frac{v}{i+v}\Big)^\gamma,\qquad
 \sum_{u=1}^i J_u\frac{K(i-u,v)}{K(i,v)}
 \le 1-(1-C_\gamma a h(N))T(i).
\]
The first estimate uses $T(i+v-1)\le T(i)$. Together the inequalities give the induction even for $i=0$.

For the matrix $D_k=(D(i,k+j))_{i,j\ge0}$ it follows that
\[
 \|D_k\|_{2\to2}\le (1+o_N(1))\,a h(\max(k,N))\,C_\gamma',\qquad
 C_\gamma'\longrightarrow\pi\quad(\gamma\downarrow0). \tag{F3}
\]
To see this, dominate the remaining kernel by $(s+t)^{\gamma-1}t^{-\gamma}$ at $s=i+1/2,t=j+1/2$. Use weights $s^{-1/2},t^{-1/2}$ on the two sides of Schur's test \cite{schur}. Both weighted sums are bounded by midpoint integration of convex functions, giving as a common bound the larger of
$\int_0^\infty (1+u)^{\gamma-1}u^{-1/2-\gamma}\,du$
and
$\int_0^\infty (1+u)^{\gamma-1}u^{-1/2}\,du$.
Both tend to $\pi$ by dominated convergence. Also $R_{i+1}=D(i,1)$, so $\sum_{i\ge1}R_i^2=o_N(1)$ by (F2).

\subsection{The observation law}
Convolution always uses past indices. Define
\[
 X=(I-Q)Z+\delta(I-J)e,
\]
where $Q$ is a probability mass function of finite support on positive integers. First make $\delta>0$ small, then choose $Q$, then take $N$ large. In detail, for arbitrarily small $\eta>0$ choose $Q_g\le\eta h(g+m)/g$ supported on $1\le g\le M_0$ by divergence of $H$. The term $QZ$ has arbitrarily small one-site norm by finite dependence and $\sum Q_g^2\le\eta h(1)$. These choices give the asserted approximation and supremum bounds. For $i,j\ge0$ put
\[
 E_k(i,j)=\sum_{u=0}^i R_u Q_{i+k+j-u}.
\]
This matrix vanishes for $k>M_0$. Its $u=0$ part has operator norm at most $\pi\eta h(k+m)$ by the same midpoint bound at $\gamma=0$. For fixed $Q$, the remaining part goes to zero in Hilbert--Schmidt norm uniformly for $k\le M_0$, since there are finitely many nonzero columns, each a fixed finite sum of translates of the $\ell^2$ tail $(R_i)_{i\ge1}$. In particular we may ensure $\|E_k\|_{2\to2}\le 2\pi\eta h(k+m)$ throughout.

For clarity we prove the full mixing estimate. Let $l=\min(k,m+1)$, $t=k-l+1$. Then
\[
 \rho_X(k)\le\rho_Z(l)+
 \sqrt{I_e\left(C_e\|D_k\|_{2\to2}^2+C_Z\delta^{-2}\|E_t\|_{2\to2}^2\right)}.
 \tag{F4}
\]
Let $F,G$ be centered unit-norm tests of the past and future of $X$, initially taking $G$ smooth and bounded with bounded derivatives on a finite window starting at $k$. Condition on all $Z$ and $e_{i<k}$, so $F$ is known. Call the conditional expectation of $G$ by $g$. Project $g$ onto $Z_{i\ge l}$ and the independent gap noises $e_1,\ldots,e_{k-1}$. The projection contributes at most $\rho_Z(l)$ to $|\E FG|$ since the gap noises are independent of $F,Z$ and the past noise is independent of $Z$. Bound the residual by its $L^2$ norm.

Conditional on these projection variables, $Z_{i<l}$ and $e_{i\le0}$ are independent groups satisfying (F1) and the innovation product inequality. To estimate the gradient of $g$, changing a past noise coordinate $e_{-j}$ by a unit has the same infinitesimal effect on the future observations as changing the future noises $e_{k+i}$ by $-D_k(i,j)$. This follows by inverting the triangular future matrix $I-J$ on the finite window. Indeed the matrix multiplying future noises is $\delta(I-J)$ and the immediate change is $-\delta J_{i+k+j}$ in row $i$. Applying the triangular inverse with entries $R_u$ gives the displayed column of $-D_k$. For $Z_{l-1-j}$ the corresponding vector is $-\delta^{-1}E_t(i,j)$.

By integration by parts in each future innovation, the vector of expected derivatives of $G$ with respect to the future noises has squared length at most $I_e$ times the conditional variance of $G$. Indeed the scores $-f'(e_i)/f(e_i)$ divided by $\sqrt{I_e}$ are orthonormal and centered, so this is Bessel's inequality. Denote the vector by $z$ and the projection field by $\mathcal P$. The gradients in the two independent groups are $-D_k^\top z$ and $-\delta^{-1}E_t^\top z$. Thus
\[
 \E\Var(g\mid\mathcal P)
 \le C_e\E\|D_k^\top z\|^2+C_Z\delta^{-2}\E\|E_t^\top z\|^2 .
\]
Since $\E\|z\|^2\le I_e\E G^2=I_e$, taking a square root gives precisely the second term in (F4). For an infinite past, set only the noises $e_{-j}$ with $j>J_0$ to zero in the future test. Leave the future triangular matrix and all the gap noises unchanged. The gradient now uses a column restriction of $D_k$, so the same norm bound holds. On the finite observation window the sums converge uniformly as $J_0\to\infty$ by boundedness of the innovations and $\sum J_i=1$. Hence both the projection and the conditional variance estimate pass in $L^2$. This argument places no smoothness restriction on the past test. Approximation on finite windows then gives (F4) on the entire fields.

Here is an order of choices which leaves slack in both ranges. Fix the innovation density and $\gamma$ first, so $\sqrt{I_e C_e}\,a C_\gamma'<d$ by (F3). With $Z$ already chosen, make $\delta$ small to meet the two approximation tolerances. For $k\le M_0+m$, the first term is at most $d_0 h(k)$, since it vanishes when $k>m$. The second matrix has norm at most $2\pi\eta h(k)$ because $t+m\ge k$. Choose $\eta$ sufficiently small in terms of $d-d_0,\delta,I_e,C_Z$, then $N$ large enough that the first matrix costs arbitrarily little relative to $h(k)$ on this finite range. For $k>M_0+m$ only the noise matrix remains. Our strict initial choice and a final enlargement of $N$ in (F3) suffice on this whole range. This proves the mixing bound.

Finally $(I-Q)Z$ has partial sums bounded in $L^2$ by cancellation. The independent filtered noise has variance at length $n$, in units of $\delta^2\Var(e_0)$, given by
\[
 \sum_{j=0}^{n-1} T(j)^2+\sum_{j\ge0}(T(j)-T(j+n))^2 .
\]
The first sum is at least $n T(n)^2$ and is $O(n T(n)^2)$ since $T(j)/T(n)\le C(n/(j+1))^{1/4}$ for $j<n$, by the product formula and $h\to0$. The second sum up to $n$ has the same upper bound, and beyond $n$ use $T(j)-T(j+n)\le CnT(n)/j$. This proves (F). \hfill\(\square\)

\section{Rare finite strings and the improved bound}\label{strings}

We prove $d_{\rm aff}\le\pi R/3$. The two opposed requirements on each layer are a large variance at its chosen length and a small effect on the layers that follow. Lemma~\ref{filter} supplies the second property after the first has been arranged.

To prove the upper bound let $d>\pi R/3$, and choose $a>0$, $0<\epsilon<1/4$, $d_0<d$ with
\[
 \pi a/(1-\epsilon)<d_0,\qquad (3-\epsilon)a>R.
\]
We use a string of like-signed points with independent random gaps. The growth of its typical size contributes $a$ to the exponent, and the independent channel removes the old layers with exponent $2a$.

\subsection{The geometric string}
Take a large integer $D$. Set
\[
 p=\exp(-(1-\epsilon)aH(D)),\quad r=1-p,\quad N=\lceil p^{-2}\rceil,
 \quad A=\lceil 2N/\epsilon\rceil,\quad b_g=a h(Ag)/g .
\]
Let $M$ have law $p_m=p r^{m-1}/(1-r^N)$ on $1\le m\le N$. Conditional on $M$, take $M$ points with a single common fair sign, spaced by independent positive integer gaps of tail $S(t)=\PP(G>t)$. We require
\[
 S(0)=1,\quad S(D)=0,\qquad
 s_g=S(g-1)-S(g)\le b_g(S(g-1)+p/r). \tag{U1}
\]
Take equality until it would make $S(g)$ negative, then set it to zero. Indeed while positive $S+p/r$ decreases by the factor $1-b_g$ at each step. The total logarithmic decrease required is $\log(1/p)$, and
\[
 \sum_{g=1}^D b_g\ge a(H(A(D+1))-H(A))\ge aH(D)-o(H(D))
\]
since $\log A=O(H(D))$ and $H(t)=o(\log t)$. Thus (U1) is feasible, with all $b_g<1$ for large $D$.

\subsection{Looking through a cut}
Let $\nu$ be the sum over all translations of the law of a single string. For nonnegative tests $F,G$ of its past through zero and future from $k$, each vanishing on an empty observation, we claim
\[
 \int F G\,d\nu\le d_0 h(k)
 \left(\int F^2\,d\nu\int G^2\,d\nu\right)^{1/2}. \tag{U2}
\]

Figure~\ref{fig:gap} indicates the kernel for a single cut. First we must ensure that its gap is long enough for the assigned rate. This is why the definition of $b_g$ uses $Ag$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[->](-.35,0)--(11.22,0);
\foreach \x in {1,1.67,2.1,4,8,8.55,10.4}\fill (\x,0) circle(2.3pt);
\foreach \x in {5.5,6.5}\draw[dashed](\x,-.35)--(\x,1.24);
\foreach \x in {5.5,6.5} \draw (\x,.07)--(\x,-.07);
\draw[<->](4,.56)--(5.5,.56) node[midway,above] {$x$};
\draw[<->](6.5,.56)--(8,.56) node[midway,above] {$y$};
\draw[<->](5.5,.56)--(6.5,.56) node[midway,above] {$1$};
\draw[<->](4,-.42)--(8,-.42) node[midway,below] {$g=x+y+1$};
\node at (1.83,.78) {left fragment};
\node at (9.72,.78) {right fragment};
\end{tikzpicture}
\caption{At an elementary cut the two adjacent sites are one unit apart. The crossing gap has length $x+y+1$, giving the Hilbert matrix on the two fragment distances. The other gaps are internal to one of the fragments.}\label{fig:gap}
\end{figure}

Average over the $k$ cuts between the two observation sets. If both observations are nonempty, the cuts lying in gaps shorter than $k/A$ number at most $Nk/A\le\epsilon k$. Hence it suffices to bound the integral at a single cut, keeping only strings for which the crossing gap has length $g\ge k/A$, at a cost of $1/(1-\epsilon)$. At this cut expose the two complete fragments. The original tests need only ignore the extra sites.

Measure distances $x,y=0,1,\ldots$ from the adjacent sites of the cut to the last left point and first right point, respectively. Then $g=x+y+1$. Work conditional on the common sign. The measure of a length-$m$ left fragment ending at distance $x$ is the product law of its internal gaps times
\[
 D_m(x)=p_m+q_m S(x),\qquad q_m=\PP(M>m).
\]
Indeed either the string ends there or the next gap exceeds $x$. The right analogue follows by reflection. At given $x,y$ the joint measure of fragments of lengths $m,l$ is the product of their two internal gap laws times $p_{m+l}s_g$, with $p_j=0$ above $N$.

Let $u_x$ be the square root of the integral of $F^2$ over the left fragments ending at distance $x$, and define $v_y$ analogously on the right. Sum over $m,l$ using $p_{m+l}\le p r^{m+l-1}/(1-r^N)$ and Cauchy--Schwarz. The contribution at $x,y$ is at most
\[
 u_x v_y\frac{p r s_g}{1-r^N}\sqrt{J(x)J(y)},\qquad
 J(x)=\sum_{m=1}^N\frac{r^{2m-2}}{D_m(x)}.
\]
Uniformly in $x$, $J(x)\le(1+o(1))(1-r^N)/(p(p+rS(x)))$. Indeed for $m\le N/2$ use
$D_m(x)=r^{m-1}[p+r(1-r^{N-m})S(x)]/(1-r^N)$,
and for the rest $D_m(x)\ge p_m$, giving a negligible $O(r^{\lfloor N/2\rfloor}/p^2)$ remainder. Its ratio to the proposed bound is at most $C r^{\lfloor N/2\rfloor}/p=o(1)$, even when $S(x)=1$. Substitution bounds the coefficient by
\[
 (1+o(1))\frac{r s_g}{\sqrt{(p+rS(x))(p+rS(y))}}
 \le (1+o(1))\frac{r s_g}{p+rS(g-1)} .
\] By (U1) and $x,y\le g-1$ the displayed coefficient is at most $(1+o(1)) b_g$. On retained gaps this is at most $(1+o(1)) a h(k)/(x+y+1)$.

The Hilbert matrix here has norm at most $\pi$ by the midpoint argument in (F3) at $\gamma=0$. Sum over the distances, then average over the signs by Cauchy--Schwarz. This proves (U2) for sufficiently large $D$, uniformly in $k$. By Lemma~\ref{passage} below, independent Poisson strings of any given intensity per integer start produce a stationary process with $\rho(k)\le d_0 h(k)$. These strings have deterministic diameter at most $ND$ and can be generated from independent site variables. Coordinatewise clipping preserves the bound.

For finite windows the next lemma is a consequence of Chang and Chen's formula for maximal correlation of the coordinate paths of a bivariate L\'evy process \cite[Theorem~1.2]{cc}. Encode each of the two observed fragments separately as a real jump, with zero reserved for the empty fragment. For real marks one may use a Borel isomorphism on the nonempty fragment space onto a Borel subset of $(0,1)$. The image of the finite intensity off the origin is a compound Poisson jump measure. Its bilinear norm in their theorem is exactly the optimal constant for the observed fragments. Each coordinate path up to time one reveals its own jumps and therefore the sum of its fragments. This proves the bound by projection. We give an elementary argument as well, so the precise role of the zero fragment is visible.

\begin{lemma}[From fragments to a process]\label{passage}
Suppose a finite measure on bounded-length marked words, summed over all integer translates, satisfies (U2) with bound $c(k)$ for tests of its fragments vanishing on empty fragments. Superpose independent Poisson samples at all starts, with intensity given by a common multiple of the word measure. The resulting sum process has $\rho(k)\le c(k)$.
\end{lemma}

\begin{proof}
The independent marking and superposition properties used here are described in \cite[Chs.~3 and 5]{poisson}. To control all statistics of the superposition we work before adding the words together.

It suffices to test finite windows. Only finitely many starts can affect either window. Approximate the Poisson superposition by $l$ independent trials, each selecting at most one of these starts and one word with the prescribed intensity divided by $l$. For each test subtract its value on the empty observation. Its squared mean is at most $p_l$ times its second moment, where the probability of activity $p_l$ is $O(1/l)$. The product expectation is bounded by $c(k)$ times the product of the norms by (U2), using absolute tests. Thus the trial correlation is at most $(c(k)+p_l)/(1-p_l)$.

For independent pairs maximal correlation tensorizes \cite[Theorem~6.2]{tensor}, \cite[Theorem~5.1(b)]{br}. Indeed decompose both product spaces by the subset of coordinates carrying centered factors. Distinct subsets are orthogonal across the two lists. The conditional expectation operator on a matching nonempty subset has norm at most the product of its centered norms, by successive application. Finite products are dense and countable products follow by approximation. Thus the trial bound applies also to the two sums. The binomial count converges in total variation to its Poisson limit and the conditional marks given the count have the same law. Pass first on bounded tests, then by $L^2$ approximation to the full fields.
\end{proof}

\subsection{Choosing the observation times}
Fix $0<\tau<1$ and $b>0$ with
\[
 R<(1-\tau)b,\qquad b<(3-\epsilon)a .
\]
Take $x\to\infty$ along a sequence attaining the lower limit defining $R$, and use
\[
 D=\lfloor x^{2(1-\tau)}\rfloor,\qquad n=\lfloor x^{2-\tau}\rfloor,\qquad
 w=\exp(-bH(D)).
\]
Then $w L(x)\to0$ since $H(D)\ge(1-\tau)H(x^2)-o(1)$. Write $m=\E M$. We have $m\sim1/p$, $\E M^2/m^2\to2$ and $M/m$ tends in law to a unit exponential by the geometric distribution and $pN\to\infty$, with a uniform exponential tail bound for $pM$. Also $ND=o(n)$ since $\log N=o(\log x)$.

Use independent layers on a sufficiently sparse subsequence $x_s$. Alternate $\lambda=1$ and $2$. For this layer take Poisson intensity $\lambda/n$ per start and amplitude $u=\sqrt{n w/(\lambda m)}$. The signed sum field has one-site variance $w$ because the unsigned number of hits at a site is Poisson of mean $\lambda m/n$ and the family signs are independent. Clip the field at $\pm x^{1-\tau/4}$, preserving centering by symmetry. The $L^2$ change at one site is $o(\sqrt w/n)$, since clipping requires at least $x^{\tau/4}$ hits, the count has uniformly bounded exponential moments and $u\le\sqrt{nw}$. Apply the filter lemma to this clipped field, with one-site $L^2$ tolerance $\sqrt w/n$ and supremum tolerance one, obtaining the actual layer $X_s$. It has one-site variance at most $2w$ for large $x$ and $|X_{s,0}|\le 4x^{1-\tau/4}+1$.

For $c_s=2^{-s}$, require at step $s$ that $(4x^{1-\tau/4}+1)/c_s\le x$ and $2wL(x)/c_s^2\le 2^{-s}$. If $C_{s-1}$ bounds the previous layers together in (F), also require
\[
 C_{s-1}\exp(-2aH(n_s))\le s^{-2}w_s m_s,
 \qquad
 w_s\le 2^{-s}\min\left(1,\min_{j<s} w_j m_j/n_j\right).
\]
Use $C_0=0$, omit the empty minimum and take increasing times large enough for all earlier bounds. The first condition is feasible since $b<(3-\epsilon)a$ and $H(n_s)\ge H(D_s)$. The second uses $w\to0$. The independent layers converge absolutely almost surely and in $L^2$ at each site, and the weighted moment is finite. Indeed $\sum_s\E(X_{s,0}/c_s)^2<\infty$, so $|X_0|$ is bounded by the maximum of the scaled magnitudes, whose weighted square is bounded by the sum of their weighted squares. Independent tensorization gives $\rho(k)\le d h(k)$ and (F) for the first layer ensures variance divergence.

At $n_s$, in units of $\sqrt{n_s w_s m_s}$ the other layers vanish in $L^2$ by the two selection inequalities and the elementary variance bound $2n_s^2w_r$ for layer $r>s$. More explicitly, the variance of all later layers is at most
\[
 2 n_s^2\sum_{r>s} w_r\le 2^{1-s} n_s w_s m_s ,
\]
and that of the preceding layers is at most $s^{-2}n_sw_sm_s$. Here independence permits adding variances at each fixed length, by $L^2$ convergence. Undoing filtering and clipping in the current layer costs $O(\sqrt{w_s})$ in original sum norm, negligible in the same units. Include each Poisson string in full if its first point is in the observation interval. The replacement error variance in normalized units is at most $2(ND/n)\E M^2/m^2=o(1)$ by the Poisson variance formula on the two boundary regions. The replacement is a compound Poisson sum of rate $\lambda$ with independent fair signed jumps of magnitude $M/(m\sqrt\lambda)$. Its second moment tends to two. Thus the two parities after division by $\sigma_{n_s}$ have limits
\[
 (2\lambda)^{-1/2}\sum_{i=1}^{K_\lambda} R_i E_i,\qquad \lambda\in\{1,2\},
\]
with independent Poisson count of mean $\lambda$, fair signs, and unit exponentials. For $\lambda=1$, before the final division by $\sqrt{2}$ this is the same Poisson mixture of Laplace sums as in Bradley \cite[Theorem~3.3]{br25}. His bound is on absolute regularity for a reversible Markov chain. Here the fragment calculation gives maximal correlation control, and changing the intensity produces a second incompatible limit. Their unique atom has mass $e^{-\lambda}$, unchanged by any nonconstant affine map. If some affine normalizations gave a nonconstant limit, tightness on each subsequence would bound the slopes by testing separated intervals of positive mass. The translations would then be bounded, and no subsequential slope could vanish. Extracting convergent parameters gives incompatible atom masses. \hfill\(\square\)

\section{The scalar constant from finite semidefinite programs}\label{finite}

The remaining numerical gap can be isolated in finite nonnegative matrix problems. This gives an exact variational value of the scalar critical constant for arbitrary $h,L$. It does not evaluate the amplification problems in closed form. In particular the numerical bounds of the preceding section remain useful.

\subsection{The finite problem}
For an integer $N\ge2$ use the alphabet
$\mathcal D_N=\{0\}\cup\{2^j:0\le j\le\lceil2\log_2 N\rceil\}$.
Choose a nonnegative measure $\mu$ on nonzero words $y\in\mathcal D_N^N$, with
\[
 \int\sum_i y_i^2\,d\mu=1 .
\]
For every pair of fragments $A=y_{1:i}$, $B=y_{i+k:N}$, $1\le i<i+k\le N$, impose
\[
 \left|\int F(A)G(B)\,d\mu\right|
 \le d h(k)\left(\int F(A)^2\,d\mu\int G(B)^2\,d\mu\right)^{1/2}
 \tag{C}
\]
for all real functions vanishing on the corresponding all-zero fragments. Maximize $\int(\sum y_i)^2\,d\mu$ and call the result $\Gamma_d(N)$. Each constraint is equivalent to positivity of a block matrix. On the nonzero fragments the two diagonal blocks are the marginal mass diagonals multiplied by $d h(k)$, and the off-diagonal blocks are the joint mass table and its transpose. This follows by scaling the two tests independently. In detail, the quadratic form on $(F,tG)$ has coefficients $d h(k)\int F^2$, $2\int FG$ and $d h(k)\int G^2$ in ascending powers of $t$. Nonnegativity for all real $t$ is (C), including when a marginal vanishes. Zero marginal rows of the joint table vanish and require no division. Compactness gives a maximum. It lies between $1$ and $N$, and increases weakly with either parameter by zero padding and relaxing the inequalities. For the lower bound use a singleton word, and for the upper bound apply Cauchy--Schwarz within each word. Zero padding sends every new constraint either to an old one or to a pair with one identically zero test.

With the program now defined, we prove the first assertion of Theorem~\ref{program}. In this notation it reads
\[
 \boxed{\displaystyle
 d_*=
 \inf\left\{d>0:\liminf_{x\to\infty}
 \frac{\log L(x)-\log\Gamma_d(\lfloor x^2\rfloor)}{H(x^2)}
 <\frac{2d}{\pi}\right\}.} \tag{C1}
\]

The right side contains only finite sums, integrals of the given rate, finite semidefinite programs, and scalar limits. It involves no stationary-process optimization or convergence-in-law condition. Infima of empty sets are infinite.

\subsection{Two reductions for the finite problem}

\lead{Reduction to a controlled range} For fixed $0<\xi\le1$, the same supremum on arbitrary nonnegative real coordinates, without boundedness or restrictions on nonzero values, is at most $C_\xi\Gamma_d(N)$. Moreover, in attaining a fraction $1/C_\xi$ of the finite maximum it suffices to use positive coordinates between $1$ and $N^\xi$. Indeed split positive magnitudes into intervals $[N^{j\xi},N^{(j+1)\xi})$, $j\in\mathbb Z$. Write $U_j$ for the sum of the coordinates in bin $j$. The terms $U_j U_l$ with $|j-l|\le 1+2/\xi$ sum to at most $C_\xi\sum_j U_j^2$ by $2uv\le u^2+v^2$. For the other ordered pairs each product of coordinates is at most $N^{-2}$ times the larger square, hence their sum is at most $2\sum_i y_i^2/N$.

Within each bin project away all other coordinates, divide by its lower endpoint and round down to powers of two. The numerator loses a factor at most four compared with exact rescaling, the denominator cannot increase after rounding, and (C) passes to all these projections. Discard any projected zero word, which contributes nothing to any integral. It is important to choose one bin for the entire measure. Write $B_j=\int U_j^2$ and $A_j=\int\sum_{i\ {\rm in\ bin}\ j} y_i^2$. The estimate just proved gives $\int(\sum_i y_i)^2\le C_\xi\sum_j B_j$ because $\sum B_j\ge\sum A_j$. Some bin with $A_j>0$ has $B_j/A_j\ge(\sum B_j)/(\sum A_j)$ by weighted averaging. On that bin the rounded ratio is at least $B_j/(4A_j)$, and rescaling its measure restores unit energy. For unbounded coordinates the same sums converge by $\sum B_j\le N\sum A_j$. These arguments are valid without normalizing the original measure and also when it has mass on the zero word. A signed input can first be replaced by its absolute value.

\lead{Reduction to shorter words} If $2\le m\le N$, split a word into consecutive blocks of length $m$ with a possible partial last block. Sum odd and even blocks separately. Bisection of a list of one parity, padded to the next power of two, bounds its second moment by $(1+d h(m+1))$ per level times the sum of the block second moments, by (C). Tests on noncontiguous sublists are allowed by ignoring the other sites. Adding the parities costs at most two. Hence
\[
 \Gamma_d(N)\le C\Gamma_d(m)
 (1+d h(m+1))^{\lceil\log_2\lceil N/m\rceil\rceil}. \tag{C2}
\]
Here and below $C$ absorbs the preceding real-coordinate comparison at $\xi=1$. In particular for fixed $0<\tau<1/2$, $N=\lfloor x^2\rfloor$ and $m=\lfloor x^{2(1-\tau)}\rfloor$,
\[
 \log\Gamma_d(N)-\log\Gamma_d(m)
 \le O(1)+C d\tau H(x^2),
 \tag{C3}
\]
with an absolute $C$, by $h(m+1)\log m\le H(m)$.

\subsection{Why every failure must appear in the finite tests}

Suppose a process with $\rho\le d h$ fails the scalar CLT. Fix $d'>d$ and $a>2/\pi$. For any $0<\tau<1/4$, take $x=n^{(1-\tau)/2}$ and $N=\lfloor x^2\rfloor$. Choose the largest integer $m\le\lfloor n^{1-2\tau}\rfloor$ with $h(m)\ge n^{-\tau/2}$. It exists and tends to infinity since $H$ diverges. In a block of length at most $m$, replace $X_i$ by $|X_i|\mathbf1_{\{|X_i|>x\}}$. Its chance of being nonzero is at most $m\Pr(|X_0|>x)=O(n^{-\tau})$. The law of the block satisfies (C) with $d'$ for all large $n$. Indeed the centered covariance costs at most $d h(k)$ times the product of the uncentered norms and the product of the means costs at most $O(n^{-\tau})$ times that product by Cauchy--Schwarz. This fits in $(d'-d)h(k)$ for $k\le m$. The cutoff at $m$ serves precisely this purpose. A jump to an arbitrarily small $h(m+1)$ can obstruct an uncentered estimate on a longer word. Beyond this cut we estimate centered sums instead.

For every $l\le n$ use the two-parity estimate also on the centered tail sums over blocks of size $m$. Their individual second moments are bounded by the uncentered absolute-tail estimate from the first reduction. If $m<\lfloor n^{1-2\tau}\rfloor$ the extra bisection factor is bounded since $h(m+1)<n^{-\tau/2}$. Otherwise it is at most $C\exp(C d\tau H(n))$ for $0<\tau<1/4$, by the same calculation as (C3). Monotonicity of $\Gamma_{d'}$ therefore gives, with $T_l$ the sum of the centered observations truncated at $x$,
\[
 \|S_l-T_l\|_2^2\le
 C l\, e^{C d\tau H(n)}\Gamma_{d'}(N)
 \E[X_0^2\mathbf1_{\{|X_0|>x\}}].
\]
Divide by the lower bound in (H4) for all sufficiently large $l$. Since $H(x^2)\ge(1-\tau)H(n)$, if the lower limit in (C1) at $d'$ exceeded $(ad+C d\tau)/(1-\tau)$, the normalized error would tend uniformly to zero. The last step of Section~\ref{variance} would then prove the CLT. Letting $\tau\downarrow0$ and $a\downarrow2/\pi$ shows that the lower limit at $d'$ is at most $2d/\pi<2d'/\pi$. In particular every $d'$ strictly above an actual failure multiplier belongs to the set on the right of (C1). Its infimum is therefore at most $d_*$. This use of slack is why no statement about the endpoint follows.

\subsection{How a finite witness produces a failure}

Conversely take $d>0$ satisfying the strict inequality on the right of (C1). We construct a counterexample with coefficient at most $d' h$ for every $d'>d$. Set $a=d/\pi$ so that $\pi a<d'$. Choose $0<3\eta<2a$ sufficiently small, and then $0<\tau<1/4$ sufficiently small, so that along an unbounded sequence of $x$,
\[
 \log L(x)-\log\Gamma_d(m)
 \le (2a-3\eta) H(n),\qquad
 m=\lfloor x^{2(1-\tau)}\rfloor,\quad n=\lfloor x^{2-\tau}\rfloor .
\]
The loss in the strict inequality can be made less than its slack by first choosing $3\eta$ small and then choosing $\tau$ so $(2a-3\eta)\tau/2+C d\tau$ is smaller than the remaining slack. This uses (C3) and $H(n)/H(x^2)\ge 1-\tau/2-o(1)$. Use a finite measure $\mu$ on words of length $m$ as in the first reduction with $\xi=\tau/32$, normalized by the integrated sum of squares. Each positive entry is between $1$ and $m^\xi$. Thus $\mu$ has mass at most one, and
\[
 K=\int\left(\sum y_i\right)^2\,d\mu\ge c_\tau\Gamma_d(m).
\]

Use the Poisson construction for the translates of these words, each carrying an independent common fair sign. At every integer start the intensity measure on words is $(w/u^2)\mu$, with amplitude multiplier $u$, where
\[
 w=e^{-\eta H(n)}/L(x),\qquad u=x^{1-\tau/4}.
\]
The uncentered inequality (C) holds after translating, adding signs and summing over starts, by Cauchy--Schwarz. If a word cannot meet one side its product contributes zero. Lemma~\ref{passage} therefore gives the exact $\rho$ bound $d h$. The field is stationary, generated causally from finitely many i.i.d. sites, with one-site variance $w$.

At the observation length $n$, the chance of any active word hitting the interval is at most $(n+m)w/u^2=o(1)$. The variance is nevertheless asymptotic to $nwK$, by the Poisson identity since $n-m+1$ translations fit fully inside and the remaining $O(m)$ boundary translations contribute at most $K$ each before multiplication by $w$. Before we assign its sign, every partial word sum is at most the full sum by nonnegativity. Also $wK\ge c_\tau\exp(-(2a-2\eta)H(n))$.

Clip at $x^{1-\tau/8}$, with one-site $L^2$ loss $o(\sqrt w/n)$. Indeed the number of hits has mean at most $w/u^2$ by the lower bound one on positive entries and the normalization of $\mu$. A single hit contributes at most $u m^\xi\le x^{1-3\tau/16}$.

Clipping requires at least $x^{\tau/16}$ hits. For a Poisson count $J$ of mean $v\le1$, $\E[J^2 e^J]\le C v$, which proves the stated loss. Apply the filter lemma with $d'$ as outer coefficient and $d$ as inner coefficient, at $L^2$ tolerance $\sqrt w/n$ and supremum tolerance one. The resulting layer has variance at one site at most $2w$, magnitude at most $4x^{1-\tau/8}+1$, and satisfies (F). Its $n$-term sum divided by $\sqrt{nwK}$ tends to zero in probability while its variance in these units tends to one.

Take a sparse sequence of these layers, with independent site inputs. Use exactly the selection conditions of Section~\ref{strings}, in the choice of observation times, with $m_s$ there replaced by $K_s$ and the new one-site magnitude bound just proved. They are feasible since $wL(x)\to0$, $w\to0$, and $wK e^{2aH(n)}\to\infty$.

The same comparisons give the weighted moment, stationary sequence, divergence of the full variance sequence, and bound $\rho\le d'h$. Earlier and later layers are negligible in $L^2$ at the selected times. Consequently $S_{n_s}/\sigma_{n_s}\to0$ in probability. This proves the reverse inequality in (C1). \hfill\(\square\)

Formula (C1) leaves attainment open. Collapse along a subsequence alone does not exclude a nondegenerate affine limit on a different scale. The two-sided bounds in Section~\ref{strings} treat that stronger failure separately.

\section{Why the constants survive time reversal}
For clarity, $d_*$ denotes the infimum allowing a failure of the variance-normalized scalar CLT. Write $d_{\rm aff}$ for the infimum allowing failure of every deterministic affine normalization to yield a nondegenerate limit. Both use $\rho(k)\le d h(k)$ at every lag. Let a superscript $\mathrm{rev}$ impose invariance of the entire law under time reversal. Then
\[
 d_*^{\rm rev}=d_*,\qquad d_{\rm aff}^{\rm rev}=d_{\rm aff}.
\]
In fact the admissible sets of constants are identical before taking infima. We give a direct argument for arbitrary affine limits.

Let $\widetilde X_t=(X_t+X'_{-t})/2$. Swapping the two independent copies proves reversal invariance. The rate bound for $\rho$ is preserved because the coefficient is symmetric and independent products take the larger coefficient. For the latter fact, separate a centered product-space statistic into the two one-coordinate terms and the remainder with both conditional means zero. These parts are orthogonal. Conditional expectation to the opposite side contracts the first two by their respective coefficients and the remainder by their product, by applying each coordinate projection separately. The weighted moment is finite since $|\widetilde X_t|$ is bounded by the larger of the two magnitudes.

At each length the sum has law $(S_n+S'_n)/2$, with variance $\sigma_n^2/2$. If the new sequence has a standard CLT, every subsequential limit of $S_n/\sigma_n$ must have its i.i.d. sum divided by $\sqrt2$ standard Gaussian. Continuity of the characteristic function at zero and uniqueness of the continuous square root give the standard Gaussian itself.

Suppose now that the averaged sums, centered at $t_n$, divided by $s_n>0$ and multiplied by signs $\epsilon_n$, have nonconstant limit $V$. Write $A_n$ for the averaged sum. We show that the characteristic function of $V$ has no zeros. This permits taking a unique convolution square root even if the target law is unspecified.

First $s_n\to\infty$. Otherwise the independent differences $A_n-A'_n$ would be tight on an unbounded subsequence. For $D_l(t)=1-|\E e^{it A_l}|^2$ this implies $\sup_l D_l(t)\to0$ at zero. Indeed for any $l$ use an index $n\ge l+k$ on that subsequence, remove $k$ observations and apply the correlation inequality to obtain
\[
 |\E e^{itA_n}|\le|\E e^{it A_l}|+\rho_{\widetilde X}(k)+k|t|\E|\widetilde X_0|.
\]
Choose $k$ large first. For fixed $K$ with $\rho_{\widetilde X}(K)<1/16$, removing $K$ terms in the second half of a doubled block bounds the error of factoring the exponentials by
$\sqrt{D_l}((\sqrt{D_l}+b)/16+b)\le D_l/8+O(t^2)$, $b=K|t|\|\widetilde X_0\|_2$.
Thus $(7/8)D_l\le 1-\sqrt{1-D_{2l}}+O(t^2)$ for $l\ge K$. At all small frequencies $D_l\le(2/3)D_{2l}+O(t^2)$ uniformly. Iteration gives $D_l=O(t^2)$ uniformly and hence bounded variances, a contradiction.

Now $(A_n-A_n')/s_n\Rightarrow V-V'=W$ by symmetry. Removing a growing gap of length $o(\min(n,s_n))$ and factoring characteristic functions gives $(A_{2n}-A'_{2n})/s_n\Rightarrow W+W'$ with independent copies. Tightness and nondegeneracy on both scales imply that along a subsequence $s_{2n}/s_n\to c\in(0,\infty)$. Thus $\varphi_W(ct)=\varphi_W(t)^2$. Necessarily $c>1$, since iterating at a small $t$ with $0<\varphi_W(t)<1$ excludes $c\le1$. Iterating toward zero now excludes any zero of $\varphi_W=|\varphi_V|^2$.

The same affine changes applied to $S_n$ give tight laws, since the square of each one-sided tail is bounded by the corresponding tail of the average. The characteristic function of any limit has square $\varphi_V(2t)$. This nonvanishing continuous function admits at most one continuous square root equal to one at zero. Hence the original sequence admits a nondegenerate affine limit. The contrapositive proves the assertion about failure multipliers in Theorem~\ref{critical}.

\section{An exact coefficient when total dependence is small}
The finite programs in Section~\ref{finite} reveal a distinction between a small cost at one cut and a small cost over all lengths. Assume $H(\infty)=\infty$. As $N\to\infty$, for any $d=d_N>0$,
\[
 \boxed{\quad d H(N)\to0\quad\Longrightarrow\quad
 \frac{\log\Gamma_d(N)}{d H(N)}\longrightarrow\frac2\pi .\quad}       \tag{W}
\]
For a fixed $d>0$ the same argument and the geometric strings give
\[
 \frac1\pi\le\liminf_N\frac{\log\Gamma_d(N)}{d H(N)}
 \le\limsup_N\frac{\log\Gamma_d(N)}{d H(N)}\le\frac2\pi .
\]
Thus the upper coefficient is already forced at small total cost. The issue for (C1) is what survives when the cost accumulates without bound.

\lead{Every distance crosses many cuts} For any feasible word measure set $p_{ij}=\int y_i y_j\,d\mu$ and $P(s)=1+2\sum_{i<j,\ j-i\le s}p_{ij}$. All terms are nonnegative and $\sum_i p_{ii}=1$. Use $\psi,I,f$ of Section~\ref{variance} and set
\[
 W(s)=1+2\sum_{i<j}p_{ij} f((j-i)/s),\quad
 sW'(s)=\frac2I\sum_{i<j}p_{ij}(\psi*\psi)((j-i)/s).
\]
The latter sum before multiplication by $2/I$ is precisely the integral, with measure $\dd c/s$, of the mixed second moment of
\[
 F_c=\sum_i y_i\psi((c-i)/s),\qquad G_c=\sum_j y_j\psi((j-c)/s).
\]
The two index sets are separated by at least $2s$. The integral of either squared test is at most $\|\psi\|_2^2 P(Ms)$ by Cauchy--Schwarz on each translate, since more distant pairs cannot contribute. Apply (C) then Cauchy--Schwarz in $c$ to get
\[
 s W'(s)\le(2\|\psi\|_2^2/I)d h(s)P(Ms)\qquad(s\ge1).
\]
Moreover $P(2s)\le W(s)$. In the same cut calculation take as test profile the indicator of $[1/2,M]$ with $M>2$. Its self-convolution is at least one on $[2,M]$ and the separation is at least $s$. Thus
\[
 P(Ms)-P(2s)\le 2M d h(s) P(Ms).
\]
For bounded $d$ and all sufficiently large $s$ this gives $P(Ms)\le (1+O_M(d h(s)))W(s)$. For any fixed starting $s_0$, $W(s_0)=1+O_{M,s_0,h}(d)$ by (C) on individual coordinates and $\sum_i p_{i,i+g}\le d h(g)$ from Cauchy--Schwarz. Integrate the logarithmic inequality to $N$ using $\int_1^N h(s)^2\,\dd s/s=o(H(N))$ and $W(N)=P(N)$. Then let $2\|\psi\|_2^2/I$ tend to $2/\pi$ as in Section~\ref{variance}. This proves the upper estimate uniformly for bounded positive $d$, however small. More precisely the logarithm is bounded by
\[
 \frac{2\|\psi\|_2^2}{I}\,dH(N)
 +O_{M,\psi,s_0,h}\left(d+d^2\int_1^N h(s)^2\frac{ds}{s}\right).
\]
For a prescribed upper bound on $d$, choose $s_0$ once so $2Mdh(s_0)\le1/2$. This leaves an error $o(dH(N))$ even for a sequence of multipliers decreasing to zero.

\lead{Two points suffice for the first variation} Write $B=\sum_{g<N}h(g)/g=H(N)+O_h(1)$ and $a=d/(\pi+2dB)$. Put mass $a h(j-i)/(N(j-i))$ on the binary word supported on $\{i,j\}$ for every $1\le i<j\le N$. Add mass at each singleton until every site has marginal mass $1/N$. This is possible since the pairs consume at most $2aB/N$ at a site.

For separated fragments only a pair with one point on each side contributes to the product. In either marginal norm the singleton terms alone contribute at least $(1-2aB)/N$ times the sum of squared test values at singleton fragments. By the Hilbert matrix bound, the normalized cost at lag $k$ is at most $\pi a h(k)/(1-2aB)=d h(k)$. Therefore
\[
 \Gamma_d(N)\ge 1+2a\sum_{g<N}(1-g/N)h(g)/g
              =1+2a(H(N)+O_h(1)).
\]
This proves (W). As a finite check, $\Gamma_d(2)=1+\min(1,d h(1))$. The upper bound follows by testing the two coordinates and the lower one by assigning half the minimum to the pair and completing the two marginal masses to $1/2$.

\lead{What repeated growth gives} For fixed $d$, choose $a,\epsilon$ with $\pi a/(1-\epsilon)<d$ as in Section~\ref{strings}. Use its unsigned string with cutoff $D=\fl{N^{1-\epsilon}}$, restricting the sum over all translations to the observation interval of length $N$. Omit empty words. The string diameter is at most $D^{1+o(1)}=o(N)$. The measure inherits (C) from (U2) by ignoring outside sites and taking absolute tests. Before normalization its integrated sum of squares is $N\E M_{\rm str}$, where $M_{\rm str}$ is the string length. Its integrated squared total is at least $(N-o(N))\E M_{\rm str}^2$ from translations fully inside. Thus the log gain is at least $(1-\epsilon)a H(D)+O(1)$. Use $H(D)\ge(1-\epsilon)H(N)-o(1)$, and send $\epsilon$ down to zero and $a$ up to $d/\pi$. This proves the fixed-$d$ lower estimate. \hfill\(\square\)

\end{document}